\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{txfonts}
\usepackage{microtype}
\newcommand{\bibface}{\normalfont}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=25mm,
            headheight=24pt,headsep=9mm,footskip=13mm]{geometry}
\newcommand{\PaperTitle}{Bijections for the Rogers--Ramanujan identities and Stanton's partial sums}
\newcommand{\ShortTitle}{Rogers--Ramanujan identities and partial sums}
\newcommand{\secfont}{\normalfont\bfseries}
\newcommand{\thmword}{Theorem}
\newcommand{\orr}{\text{ or }}
\newcommand{\andd}{\text{and}}
\newcommand{\lemword}{Lemma}
\newcommand{\propword}{Proposition}
\newcommand{\corword}{Corollary}
\newcommand{\defword}{Definition}
\newcommand{\headfont}{\normalfont\small\itshape}
\newcommand{\punc}{.}
\newcommand{\bodyface}{\normalfont}
\usepackage{array,booktabs,enumitem,fancyhdr,titlesec,needspace,caption,float}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{link}{HTML}{105B55}
\definecolor{ink}{HTML}{192D3A}
\definecolor{slate}{HTML}{405766}
\definecolor{rulegray}{HTML}{AFBFC3}
\definecolor{reserve}{HTML}{B17725}
\definecolor{moved}{HTML}{365781}
\usepackage[unicode,bookmarksnumbered,colorlinks,linkcolor=link,
            citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={},
            pdfsubject={Partition bijections and Stanton's modulo five expansions}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .4pt\hfill}}
\titleformat{\section}{\secfont\Large\color{ink}}{\thesection}{.7em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .5ex}{1.2ex}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.4em,topsep=3pt,
       itemsep=1.5pt,parsep=0pt,partopsep=0pt}
\numberwithin{equation}{section}
\newtheoremstyle{rr}{6pt}{5pt}{\bodyface}{}{\secfont}{\punc}{.65em}{}
\theoremstyle{rr}
\newtheorem{thm}{\thmword}[section]
\newtheorem{lem}[thm]{\lemword}
\newtheorem{prop}[thm]{\propword}
\newtheorem{cor}[thm]{\corword}
\newtheoremstyle{plainrr}{6pt}{5pt}{\normalfont}{}{\secfont}{\punc}{.65em}{}
\theoremstyle{plainrr}
\newtheorem{defn}[thm]{\defword}
\newtheorem{example}[thm]{Example}
\newcommand{\lead}[1]{\par\smallskip\noindent{\secfont #1}\enspace}
\newcommand{\MSet}{\operatorname{MSet}}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathcal R_b}
\newcommand{\GG}{\mathcal G_b}
\newcommand{\UU}{\mathcal U_b}
\newcommand{\VV}{\mathcal V_b}
\newcommand{\SSS}{\mathcal S_{b,N}}
\newcommand{\WW}{\mathcal W_{b,N}}
\newcommand{\GN}{\mathcal G_{b,\le N}}
\newcommand{\PS}{\Psi_{b,N}}
\newcommand{\Start}{\mathsf{Start}}
\newcommand{\End}{\mathsf{End}}
\newcommand{\el}{\varnothing}
\newcommand{\adj}{\sim_b}
\newcommand{\mul}{\mathbin{\uplus}}
\newcommand{\mm}{\mathbin{\setminus}}
\newcommand{\add}{\mathbin{\Vert}}
\newcommand{\toprow}{\operatorname{top}}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\del}{\mathsf D}
\newcommand{\ins}{\mathsf I}
\newcommand{\cut}{\mathsf C}
\newcommand{\F}{\mathsf F}
\newcommand{\inv}{\mathsf P}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cl}[1]{\left\lceil #1\right\rceil}
\newcommand{\cells}[4]{\foreach \j in {1,...,#3}
  \path[draw=#4!90!black,fill=#4!14,line width=.4pt]
       (#1+\j-1,#2) rectangle ++(1,1);}

\newcommand{\diagramstate}[2]{%
  \begin{tikzpicture}[x=\cellunit,y=\cellunit,baseline=-.75mm]
    \path[use as bounding box] (-10.5,-2.12) rectangle (10.5,2.12);
    \draw[rulegray,line width=.45pt] (0,-1.78)--(0,1.78);
    #1 #2
  \end{tikzpicture}}
\newcommand{\markcells}[3]{%
  \draw[preaction={draw=white,solid,line width=1.8pt},ink,line width=.96pt,dash pattern=on 2.35pt off 1.1pt]
       (#1,#2) rectangle ++(#3,1);}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Bijections for the Rogers--Ramanujan identities\\[3pt]
and Stanton's partial sums\par}
\end{center}
\begin{list}{}{\setlength{\leftmargin}{1.4em}\setlength{\rightmargin}{1.4em}}
\item\small
\textbf{Abstract.}\enspace
We give a uniform bijective proof of the two Rogers--Ramanujan identities and Stanton's partial sum formulas without signed cancellation.
Whenever a backward step is needed, we identify the last move by inspecting at most the top two rows on the left and checking for at most two specified residual lengths on the right.
The map never increases length from the residue side to the difference side, so it identifies the excess under any common length bound.
\end{list}

\section{Introduction}
Rogers proved the following two identities in 1894~\cite{Rogers}.
Ramanujan and Schur later rediscovered them independently~\cite{Hardy,RR1919,Schur}.
\begin{align}
 \sum_{k\ge0}\frac{q^{k^2}}{(q;q)_k}
   &=\prod_{j\ge0}\frac{1}{(1-q^{5j+1})(1-q^{5j+4})},
          \tag{RR1}\label{intro:rrone}\\[3pt]
 \sum_{k\ge0}\frac{q^{k(k+1)}}{(q;q)_k}
   &=\prod_{j\ge0}\frac{1}{(1-q^{5j+2})(1-q^{5j+3})}.
          \tag{RR2}\label{intro:rrtwo}
\end{align}
Here $q$ is a formal variable and both identities hold in $\ZZ[[q]]$. We write $(q;q)_k=\prod_{j=1}^k(1-q^j)$, with empty product~$1$.
Following MacMahon~\cite[Arts.~276 and 278]{MacMahon}, write $k^2$ and $k(k+1)$ as the sums of the first $k$ odd and the first $k$ positive even integers, respectively. These give the staircases $(2k-1,2k-3,\ldots,1)$ and $(2k,2k-2,\ldots,2)$.
Add a partition with at most $k$ parts row by row to either staircase, padding with zeros if necessary.
The result has exactly $k$ parts differing by at least two, and the second staircase also excludes the part~$1$.
Subtracting the staircase recovers the added partition. Its columns of heights $1,\ldots,k$ have independently chosen multiplicities, accounting for the factor $1/(q;q)_k$.
In the products, each positive integer in the prescribed residue classes has an independently chosen multiplicity.

Write the parts of a partition $\lambda$ in weakly decreasing order and denote its weight and length by $|\lambda|$ and $\ell(\lambda)$.
For $b=1,2$, let $\GG(n)$ consist of the partitions $\alpha$ of $n$ into parts at least $b$ differing by at least two, and $\RR(n)$ of the partitions $\beta$ of $n$ into parts congruent to $\pm b$ modulo five.
We call these difference and residue partitions, respectively. At weight zero both classes consist of the empty partition.
Taking coefficients of $q^n$ in \eqref{intro:rrone} and \eqref{intro:rrtwo} gives
\[
       \#\mathcal G_1(n)=\#\mathcal R_1(n),\qquad
       \#\mathcal G_2(n)=\#\mathcal R_2(n).
\]
On the difference side, choosing a part $a$ rules out another copy of $a$ and both its neighbours.
On the residue side, the admissibility of $a$ depends only on its residue modulo five.
This correspondence between difference and congruence conditions became a model for a family of partition theorems.
For $r\ge2$ and $1\le i\le r$, Gordon~\cite{Gordon} proved that partitions satisfying $\lambda_j-\lambda_{j+r-1}\ge2$ for $1\le j\le\ell(\lambda)-r+1$ with at most $i-1$ ones are equinumerous with partitions whose parts avoid $0,\pm i$ modulo $2r+1$.
Andrews~\cite{Andrews} obtained the corresponding $(r-1)$-fold series. Taking $r=2$ and $i=2,1$ gives \eqref{intro:rrone} and \eqref{intro:rrtwo}, respectively.
Even for modulus five a question remains about individual partitions. Given $\alpha\in\GG(n)$, how can one read a partition $\beta\in\RR(n)$ from its diagram and recover $\alpha$ uniquely from $\beta$?

\Needspace{10\baselineskip}
Schur's 1917 combinatorial proof~\cite{Schur} uses an involution for an alternating sum.
Multiplying \eqref{intro:rrone} by $(q;q)_\infty=\prod_{j\ge1}(1-q^j)$ and applying the Jacobi triple product identity on the right gives
\[
 (q;q)_\infty\sum_{k\ge0}\frac{q^{k^2}}{(q;q)_k}
        =\sum_{t\in\ZZ}(-1)^t q^{t(5t-1)/2}.
\]
Cancelling terms of opposite sign leaves the partner of a given member of $\mathcal G_1(n)$ unspecified.
In his 1940 lectures Hardy drew this distinction and asked for a direct correspondence between the two classes~\cite[p.~92]{Hardy}.

In 1981 Garsia and Milne~\cite{GMpn,GM} introduced the involution principle and gave the first bijective proof of \eqref{intro:rrone}.
They embedded the two classes in a larger set and alternated two involutions to trace a path between them.
Bressoud and Zeilberger~\cite{BZ} simplified one of the involutions and later generalized the method~\cite{BZgeneral}.
In both constructions the inverse retraces the path, again alternating the involutions on the larger set.
Boulet and Pak~\cite[\S\S3.1, 3.5]{BP} deduced \eqref{intro:rrone} from two symmetries of a generalized Dyson rank.
As they noted, their bijections establish the symmetries but leave open the problem of matching the original two classes directly.

Two questions about the matching stand out.
The first concerns the map and its inverse.
Zeilberger~\cite[p.~557]{Zeilberger} singled out \eqref{intro:rrone} as a case where he hoped to dispense with the involution principle.
For both identities Stanley~\cite[Problem 107(a), (b)]{Stanley} asked for a direct bijection with an easily described inverse.
In 2025 Stanton~\cite[\S2]{Stanton} asked, for the first identity, how to select the pairs of tableaux of the same shape that account for the summand $q^{k^2}/(q;q)_k$.\footnote{Write $T$ for the Robinson--Schensted--Knuth correspondence used by Stanton~\cite[Proposition 2.2 and Problem 2.3]{Stanton}. By Theorem~\ref{thm:main} below, the pairs $(P,Q)$ with $\ell(\Phi_1(T^{-1}(P,Q)))=k$ have the desired generating function. This test first recovers a partition from the pair. Can one read $k$ directly from the two tableaux?}
The second question is whether the matching suggests a refinement of the identity.
Andrews recalled his doubts on this point when he first heard of the Garsia--Milne construction~\cite[p.~2]{EZ}.
Pak~\cite[expanded version, end of \S3.4]{Pak} similarly observed that the iterative bijection implicit in his work with Boulet had yet to reveal a natural statistic that would give a stronger counting result.
More recently Pak~\cite[Theorem 1.1 and \S5.3]{Pak27} gave a bijective proof of a two-variable refinement of Ramanujan's identity, obtaining the two classical identities by specialization and the Jacobi triple product. On one side of his bijection stand pairs consisting of a partition into distinct parts and a difference partition. He still lists the direct matching of MacMahon's two classes as a separate problem.

We construct a bijection $\Phi_b:\RR(n)\to\GG(n)$ by moving cells between two diagrams.
The residual length of a row on the right is the number of cells remaining after we set aside those reserved for other rows.
The row lengths on the left and the residual lengths on the right, including zeros, let us track the number of parts and identify the last move at any noninitial state.
For the two sets of partitions of seven in Zeilberger's example~\cite{Zeilberger}, our matching for $b=1$ is
\[
 (6,1)\longmapsto(6,1),\qquad
 (4,1,1,1)\longmapsto(7),\qquad
 (1^7)\longmapsto(5,2).
\]
The lengths drop by $0,3,5$, respectively. In general we prove that $\ell(\Phi_b(\beta))\le\ell(\beta)$.
Under a common bound $N$ on the number of parts, the excess on the difference side therefore consists precisely of those $\alpha$ for which $\ell(\alpha)\le N<\ell(\Phi_b^{-1}(\alpha))$.
The same bound gives a starting point for the construction.
Write $\GN(n)$ for the set of members of $\GG(n)$ with at most $N$ parts. Its cardinality is the coefficient of $q^n$ in the sum in \eqref{intro:rrone} or \eqref{intro:rrtwo} truncated at $k=N$.

Stanton~\cite[Theorems 3.3 and 6.3]{Partial} expanded these partial sums as fivefold sums to base $q^5$.
In \S8, equation~(7), he asked for a bijective proof of the first expansion.
To describe the objects on the fivefold side, let $S_b=\{0\}\cup\{b,b+1,\ldots\}$.
Write $\MSet_N(S_b)$ for the set of multisets of size $N$ on $S_b$.
For a finite multiset $W$ of nonnegative integers, let $E(W)$ count unordered pairs of entries $u,v$ with $u-v\equiv\pm2b\pmod5$. All counts and sums take multiplicities into account. Put
\[
       \omega(W)=\sum_{w\in W}w+5E(W),\qquad
       \WW(n)=\{W\in\MSet_N(S_b):\omega(W)=n\}.
\]
As we show in Section~\ref{sec:partial}, Stanton's two formulas say that $\#\GN(n)=\#\WW(n)$.
Raising $N$ by one retains every difference partition. For multisets even adjoining a zero can change the weight.
With $b=1$, for instance, the weights of $\{0,2\}$ and $\{0,0,2\}$ are $7$ and $12$.
Our main construction is the following family of compatible finite bijections. Our row operations give both a matching at each bound and a weight-preserving injection from multisets of size $N$ to those of size $N+1$.
\Needspace{12\baselineskip}
\begin{thm}\label{thm:finite}
For $b=1,2$ and $n,N\ge0$, the same row operations give bijections
$\PS$ and injections $\iota_{b,N}$ making the following diagram
commute. The right vertical map is inclusion.
\[
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,baseline=(current bounding box.center)]
 \node (a) at (0,0) {$\WW(n)$};
 \node (b) at (6.3,0) {$\GN(n)$};
 \node (c) at (0,-1.62) {$\mathcal W_{b,N+1}(n)$};
 \node (d) at (6.3,-1.62) {$\mathcal G_{b,\le N+1}(n)$};
 \draw[->] (a)--node[above]{$\PS$}(b);
 \draw[->] (c)--node[below]{$\Psi_{b,N+1}$}(d);
 \draw[->] (a)--node[left]{$\iota_{b,N}$}(c);
 \draw[->] (b)--node[right]{$\mathrm{incl.}$}(d);
\end{tikzpicture}
\]
A single backward path from $\alpha\in\GG(n)$ gives
$W_N=\PS^{-1}(\alpha)$ for $N=\ell(\alpha),\ell(\alpha)+1,\ldots$ in succession.
\end{thm}

Return to the pair $(4,1,1,1)\mapsto(7)$. Starting from $(7)$ we obtain
\[
  W_1=\{7\},\qquad W_2=\{0,2\},\qquad
  W_3=\{1,1,5\},\qquad W_4=\{0,1,1,5\}.
\]
The count stabilizes at $N=2$, since no difference partition of seven
has more than two parts. The preimage of $(7)$ stabilizes up to zeros
only at $N=3$. The residue partition determines this threshold.
For $\beta\in\RR(n)$ let $m$ be the number of parts congruent to
$-b$. List those congruent to $b$ as $5d_1+b,\ldots,5d_p+b$ with
$d_1\le\cdots\le d_p$. Set
\begin{equation}\label{eq:tau}
 h_b(\beta)=\max\bigl(\{0\}\cup\{i:1\le i\le p,\ d_i+i\le m\}\bigr),
 \qquad \tau_b(\beta)=\ell(\beta)-h_b(\beta).
\end{equation}
\Needspace{9\baselineskip}
\begin{thm}\label{thm:main}
The bijections of Theorem~\ref{thm:finite}, together with merging
and splitting rows, give a bijection $\Phi_b:\RR(n)\longrightarrow\GG(n)$.
For $\alpha=\Phi_b(\beta)$ we have
\[
              \ell(\alpha)\le\tau_b(\beta)\le\ell(\beta).
\]
Write $\mul$ for multiset union with multiplicities added. For every $N\ge\ell(\alpha)$,
\begin{equation}\label{eq:exact}
             W_{N+1}= W_N\mul\{0\}
              \quad\Longleftrightarrow\quad N\ge\tau_b(\beta).
\end{equation}
\end{thm}
For $\beta=(4,1,1,1)$, $m=1$ and all $d_i=0$, so \eqref{eq:tau} gives $h_1(\beta)=1$ and $\tau_1(\beta)=3$.
In general $h_b(\beta)$ counts the mergers made before the finite bijection begins, and $\tau_b(\beta)$ is the number of rows left after merging.
The drop in length thus has two contributions, one from the mergers and one from the subsequent moves between the diagrams. Examples~\ref{ex:first} and~\ref{ex:second} illustrate this distinction at weight twelve. In the first, only the merger reduces the length. In the second, a further row disappears during the moves between the diagrams.
Ballantine and Folsom~\cite{BF} studied the difference of the total lengths in the two classes, and Folsom~\cite[Theorems 1.1 and 1.2, Problems 1 and 2]{Fo} went on to prove inequalities for binomial moments of length and asked for simpler combinatorial interpretations.
In Section~\ref{sec:poly} we use \eqref{eq:exact} to count the two contributions separately, obtaining a positive interpretation of the moment differences.

\Needspace{10\baselineskip}
The key to inversion is to draw the $5E(W)$ cells as strips of five, reserving one strip for each pair counted by $E(W)$.
The algorithm of Section~\ref{sec:moves} takes a row from the right diagram to the left.
If the top two rows on the left are too close, we transfer cells between them and return the lengthened row to the right.
How can we tell whether the last move returned a row? Let $r,s$ be the top two row lengths on the left, in that order, with zeros for missing rows. Put $\delta=r-s$ and take $c_1,c_2$ as in \eqref{eq:priority2}. If the last move was a deletion and $b\mid\delta$, the shift by five in two residue classes leaves neither $r+c_1$ nor $r+c_2$ on the right.
Section~\ref{sec:inverse} shows that at a noninitial state the last move was a separation if and only if $b\mid\delta$ and at least one of these lengths occurs. In that case, if both occur, the returned row has residual length $r+c_1$ (Example~\ref{ex:order}).
No record of the path is needed.
A decreasing lexicographic order proves termination in Section~\ref{sec:loss}. Following a path to its end is also an instance of the unsigned involution principle as stated by Ekhad and Zeilberger~\cite[p.~2]{EZ}.
Merging and splitting then give the bijections for the classical identities in Section~\ref{sec:merge}. The pairing used in merging is precisely Zeilberger's Algorithm Z~\cite[Proposition 3.1]{BZgeneral}. Appendix~\ref{sec:steps} gives a bound on the mean number of steps.

\Needspace{10\baselineskip}
\section{Stanton's partial sums and strips of five}\label{sec:partial}
For the analytic background in quintic transformations see Garrett, Ismail and Stanton~\cite{GIS} and Stanton~\cite[\S1]{Partial}.
Write $Q=q^5$. Read residues and their subscripts modulo five.
Let $m_i$ count the entries of $W$ of residue $i$ and let $\eta_i$ be the least member of $S_b$ of that residue. Then
\[
 (\eta_0,\eta_1,\eta_2,\eta_3,\eta_4)=
 \begin{cases}
       (0,1,2,3,4)& b=1,\\
       (0,6,2,3,4)& b=2.
 \end{cases}
\]
Joining $i$ to $i+2b$ gives a cycle on the five residues, with each edge counted once. Thus $E(W)=\sum_{i=0}^4m_i m_{i+2b}$.
Stanton's partial sum formulas~\cite[Theorems 3.3 and 6.3]{Partial} take the form
\begin{equation}\label{eq:partial}
 \sum_{k=0}^{N}\frac{q^{k(k+b-1)}}{(q;q)_k}
  =\sum_{\substack{m_0+\cdots+m_4=N\\m_i\ge0}}
     \frac{q^{\sum_{i=0}^4\eta_i m_i+5\sum_{i=0}^4m_i m_{i+2b}}}
          {\prod_{i=0}^4(Q;Q)_{m_i}} .
\end{equation}
The left side follows by staircase removal.
On the right, entries of residue $i$ have the form $\eta_i+5t$.
Sorting the $m_i$ values of $t$ and deleting zeros gives a partition with at most $m_i$ parts, accounting for $1/(Q;Q)_{m_i}$.
Padding back to $m_i$ entries reverses this step.
For $b=2$, the step $2b\equiv-1\pmod5$ joins consecutive residues. Since $1\notin S_2$, the term $6m_1$ is Stanton's $6n_6$.
Thus Theorem~\ref{thm:finite} proves \eqref{eq:partial} coefficient by coefficient.

For $b=1$, keep the $k$ row lengths left by staircase removal, including zeros.
Grouping them by residue with group sizes $t_0,\ldots,t_4$ rewrites the left side as
\[
 \sum_{\substack{t_0,\ldots,t_4\ge0\\ k=t_0+\cdots+t_4\le N}}
        \frac{q^{k^2+\sum_{i=0}^4 i t_i}}{\prod_{i=0}^4(Q;Q)_{t_i}}.
\]
Starting with these five groups, pad the parameters in each group with zeros, restore the row lengths in the prescribed residue class, combine and sort in decreasing order, and add back the staircase to obtain $\alpha$.
Apply $\Psi_{1,N}^{-1}$ and group the entries as on the right of \eqref{eq:partial}.
Each step is reversible, giving the bijection requested by Stanton~\cite[\S8, equation (7)]{Partial}.

\Needspace{7\baselineskip}
\lead{Actual and residual lengths.}
In $\ZZ/5\ZZ$ write
\[
 A_b=\{0,b,-b\},\qquad B_b=\{2b,-2b\},\qquad
 u\adj v\ \Longleftrightarrow\ (u-v)\bmod 5\in B_b.
\]

The sets $A_b$ and $B_b$ partition the five residues.
Given any finite multiset $W$ of nonnegative integers, start with one row of $u$ cells for each $u\in W$.
Whenever $u-v\equiv2b\pmod5$, append to row $u$ a strip of five cells reserved for row $v$.
Since $2b\not\equiv-2b\pmod5$, each unordered pair with $u\adj v$ contributes exactly one strip.
The actual row lengths and the total number of cells are
\begin{equation}\label{eq:weight}
 a_W(u)=u+5\#\{v\in W:u-v\equiv2b\pmod5\},\qquad
 \omega(W)=\sum_{u\in W}u+5E(W).
\end{equation}
Sort the rows by decreasing actual length, recording also the number of rows of actual length zero.
Since $a_W(u)\equiv u\pmod5$, we can read the $m_i$ from the actual lengths and recover $W$ by subtracting $5m_{a-2b}$ from each actual length $a$.
A row of actual length zero has residual length zero. The converse fails already for $b=1$ and $W=\{0,3\}$, where the row of residual length zero has actual length five.

\lead{Placement of the strips.}
Each edge of the cycle can independently be assigned to one of its endpoints. Assigning $\{i,j\}$ to $i$ adds $5m_j$ cells to each row of residue $i$.
All $2^5$ assignments lead back to the same residual lengths by counting residues and removing the assigned strips.
Stanton~\cite[Corollaries 3.2 and 6.2]{Partial} specifies one assignment for each identity. The others give variants of the corresponding five-tuples.
For example, with $b=1$ and $W=\{0,2\}$, Corollary 3.2 assigns the strip to the row of residue zero, giving actual lengths $5,2$.
Our convention \eqref{eq:weight} gives $7,0$, whose zero row fails the lower bound in condition (2) of that corollary. We use \eqref{eq:weight} throughout.

\lead{Deletion and insertion.}
To delete a row of residual length $x$, remove its $x$ available cells and transfer its strips to the rows for which they were reserved.
Strips held for the deleted row become available where they lie.
In either case the other row gains five in residual length.
Write $\ind{P}$ for the indicator of $P$ and $\mm$ for subtraction of multiset multiplicities.
Deleting one copy of $x\in W$ and inserting one copy of $x\ge0$ are defined by
\begin{equation}\label{eq:DI}
\begin{aligned}
 \del_x W&=\{u+5\cdot\ind{u\adj x}:u\in W\mm\{x\}\},\\
 \ins_x W&=\{u-5\cdot\ind{u\adj x}:u\in W\}\mul\{x\}.
\end{aligned}
\end{equation}
Insertion requires all resulting entries to be nonnegative.
Even $\del_0$ removes one entry. Figure~\ref{fig:strip} illustrates a transfer.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.43cm,y=.43cm,>=Stealth,font=\small]
  \cells{0}{1}{3}{link}\cells{3}{1}{5}{reserve}\cells{0}{0}{4}{link}
  \markcells{3}{1}{5}
  \draw[->,thick,slate] (9.5,1)--(14,1) node[midway,above=2pt] {$\del_3$};
  \cells{15.5}{.5}{3}{moved}
  \draw[rulegray,thick] (20,-.35)--(20,2.35);
  \cells{21.5}{.5}{9}{link}\markcells{25.5}{.5}{5}
  \node[below] at (4,-.22){$W=\{3,4\}$};
  \node[below] at (17,-.22){$L=(3)$};
  \node[below] at (26,-.22){$W'=\{9\}$};
\end{tikzpicture}
\caption{For $b=2$ we have $3-4\equiv2b\pmod5$. The five cells inside the dashed outline are released, so all nine cells on the right are available.}
\label{fig:strip}
\end{figure}
\begin{lem}\label{lem:weight}
Deletion and insertion are inverse on their respective domains, and
\[
  \omega(\del_x W)=\omega(W)-x,\qquad
  \omega(\ins_x W)=\omega(W)+x.
\]
\end{lem}
\begin{proof}
Changing a length by five preserves its residue, so both operations change the same other rows.
After deletion, reinsertion restores the original multiset. After insertion, deleting any copy of $x$ has the same effect.
If $e$ other rows are affected, deletion changes the sum of the residual lengths by $-x+5e$ and removes $e$ strips, decreasing the weight by $x$. Reversing the operation gives the second equality.
\end{proof}

\section{Row moves and their inverses}\label{sec:moves}
We take a row from the right and move its available cells to the top of the left diagram. If the top two rows differ by less than two, we move some cells from the lower row to the upper one and return the longer row to the right. The shortened row may now be too close to its neighbour below, in which case we separate again.

Write the positive row lengths on the left in weakly increasing order \emph{from bottom to top} as $L=(a_1,\ldots,a_k)$. Put $\ell(L)=k$, $|L|=\sum_i a_i$, $\toprow L=a_k$ and $\toprow\el=0$. Write $L\add r$ for the result of appending a top row of length $r$, with $L\add0=L$. On the right we retain every occurrence of residual length zero.
Call $L$ \emph{stable} if it is empty or if $a_1\ge b$ and $a_{i+1}-a_i\ge2$ for $1\le i<k$. The total number of rows is $M(L,W)=\ell(L)+\#W$.

\Needspace{9\baselineskip}
\begin{defn}\label{def:state}
Let $\SSS(n)$ consist of the states $(L,W)$ with $|L|+\omega(W)=n$, $M(L,W)\le N$ and the following properties. Here $W$ is a finite multiset of nonnegative integers and $r=\toprow L$.
\begin{enumerate}
\item If $k\ge1$, then $a_1\ge b$ and removing the top row leaves a stable diagram. If $k\ge2$, then $a_k-a_{k-1}\in S_b$.
\item For each $w\in W$ we have $w-r\in S_b$.
\item If $b=1$ and the top two rows on the left are equal, neither $r+2$ nor $r+3$ belongs to $W$.
\end{enumerate}
\end{defn}
Only the top two rows may violate the gap required for stability. Lemma~\ref{lem:take} will explain how taking a row produces the two exclusions in (iii). For fixed $b,n,N$ define the initial and final sets
\[
 \Start=\{(\el,W):W\in\WW(n)\},\qquad
 \End=\{(L,\el):L\text{ stable},\ |L|=n,\ \ell(L)\le N\}.
\]
When the left diagram is empty, (ii) puts every entry of $W$ in $S_b$. Such a state is initial exactly when $\#W=N$. A state with empty right diagram is final exactly when the left diagram is stable.

\Needspace{9\baselineskip}
\lead{The forward move $\F$.}
Stop at $\End$. Otherwise choose the move according to stability on the left.
\begin{enumerate}[label=\textup{\arabic*.}]
\item \emph{Taking a row.} If $L=T$ is stable, put $s=\toprow T$. Group the integers starting at $s$ into consecutive blocks of size $b$. Take the largest residual length present in the first block meeting $W$. Equivalently, use lexicographic order to set
\begin{equation}\label{eq:priority}
 r=\underset{w\in W}{\operatorname{arg\,min}}\,
   \bigl(\fl{(w-s)/b},-w\bigr),\qquad
 \F(T,W)=(T\add r,\del_r W).
\end{equation}
Even for $r=0$, delete one occurrence of zero and update the remaining entries by \eqref{eq:DI}.
\item \emph{Separation.} If the left diagram is unstable, denote the lengths of its top two rows in this move by $u,v$ in bottom-to-top order. Write $L=T\add u\add v$ and put $s=\toprow T$. Move $d$ cells from the row of length $u$ to the row of length $v$ and return the lengthened row to the right. Put
\begin{equation}\label{eq:cut}
 d=b+((u-s)\bmod b),\qquad r=u-d,\qquad x=v+d.
\end{equation}
We use the least nonnegative remainder. Thus $r$ starts the block immediately preceding the one containing $u$. This move, denoted by $\cut_{u,v}$, gives
\[
             \F(T\add u\add v,W)=(T\add r,\ins_x W).
\]
\end{enumerate}
Both moves preserve weight whenever defined, by Lemma~\ref{lem:weight} and the equality $r+x=u+v$ in a separation.

\Needspace{10\baselineskip}
\lead{The backward move $\inv$.}
Stop at $\Start$. Otherwise put $r=\toprow L$, let $T$ be the diagram below this row and put $s=\toprow T$. For $L=\el$ take $T=\el$ and $r=s=0$. Write $\delta=r-s$. Only if $b\mid\delta$ do we test for $r+c_1,r+c_2$ in $W$, in that order, where
\begin{equation}\label{eq:priority2}
  (c_1,c_2)=
   \begin{cases}(3,2)& b=1,\\(4,6)& b=2.\end{cases}
\end{equation}
If $b\nmid\delta$ or neither length occurs, insert $r$,
\[
                   \inv(L,W)=(T,\ins_r W).
\]
Otherwise take the first candidate $x$ present and divide $r+x$ as evenly as possible between two rows,
\begin{equation}\label{eq:balance}
  u=\fl{\frac{r+x}{2}},\qquad v=\cl{\frac{r+x}{2}},\qquad
  \inv(L,W)=(T\add u\add v,\del_x W).
\end{equation}
Once we know that the state is noninitial, we test divisibility before looking for either candidate. At most two membership tests select the branch. Executing \eqref{eq:DI} may change many residual lengths at once.

Start with $b=2$ and $(L,W)=(\el,\{2,3\})$. We must take $3$ first, obtaining $((3),\{7\})$. Although $7=3+4$, the odd gap $\delta=3$ calls for inserting $3$ on the way back. Taking $2$ instead would give $((2),\{8\})$. Now $\delta=2$ and $8=2+6$, so the backward rule would undo a separation, producing $(5,5)$ on the left.

\begin{thm}\label{thm:local}
The two rules give mutually inverse maps
\[
 \F:\SSS(n)\mm\End\ \longrightarrow\ \SSS(n)\mm\Start,\qquad
 \inv:\SSS(n)\mm\Start\ \longrightarrow\ \SSS(n)\mm\End.
\]
\end{thm}

\Needspace{.46\textheight}
\begin{example}\label{ex:first}
Take $b=1$, $N=3$ and $W=\{1,5,6\}$. Read down the $\F$ column to reach each state from the one above, and up the $\inv$ column to go back. The symbols $\del_x,\ins_x$ describe only the updates on the right. Blue cells belong to the left diagram, and green cells are available on the right. The dot follows one cell through a separation.
\begin{center}
\small
\def\cellunit{2.87mm}
\setlength{\tabcolsep}{1.5pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ccccccc@{}}
\toprule
  $i$ & $\F\downarrow$ & $L$ & Left\hspace{18mm}Right & $W$ & $M$ & $\inv\uparrow$\\
\midrule
  $0$ & $\text{--}$ & $\el$ &
         \diagramstate{\node[slate] at (-5.5,0) {$\el$};}%
           {\cells{1}{-1.5}{1}{link}\cells{1}{-0.5}{5}{link}\cells{1}{0.5}{6}{link}}
    & $\{1,5,6\}$ & $3$ & $\text{--}$ \\
  $1$ & $\del_{1}$ & $(1)$ &
         \diagramstate{\cells{-10}{-0.5}{1}{moved}}%
           {\cells{1}{-1}{5}{link}\cells{1}{0}{6}{link}}
    & $\{5,6\}$ & $3$ & $\ins_{1}$ \\
  $2$ & $\del_{5}$ & $(1,5)$ &
         \diagramstate{\cells{-10}{-1}{1}{moved}\cells{-10}{0}{5}{moved}}%
           {\cells{1}{-0.5}{6}{link}}
    & $\{6\}$ & $3$ & $\ins_{5}$ \\
  $3$ & $\del_{6}$ & $(1,5,6)$ &
         \diagramstate{\cells{-10}{-1.5}{1}{moved}\cells{-10}{-0.5}{5}{moved}\cells{-10}{0.5}{6}{moved}\fill[ink] (-5.5,0) circle[radius=.77mm];}%
           {\node[slate] at (5.5,0) {$\el$};}
    & $\el$ & $3$ & $\ins_{6}$ \\
  $4$ & $\cut_{5,6}$ & $(1,4)$ &
         \diagramstate{\cells{-10}{-1}{1}{moved}\cells{-10}{0}{4}{moved}}%
           {\cells{1}{-0.5}{7}{link}\fill[ink] (7.5,0) circle[radius=.77mm];}
    & $\{7\}$ & $3$ & $4+7\mapsto(5,6)$ \\
  $5$ & $\del_{7}$ & $(1,4,7)$ &
         \diagramstate{\cells{-10}{-1.5}{1}{moved}\cells{-10}{-0.5}{4}{moved}\cells{-10}{0.5}{7}{moved}}%
           {\node[slate] at (5.5,0) {$\el$};}
    & $\el$ & $3$ & $\ins_{7}$ \\
\bottomrule
\end{tabular*}
\end{center}
At step~$3$ the right diagram is empty, but the top rows differ by one. With $s=1$, \eqref{eq:cut} gives $d=1$. Separate and take $7$ back. Reading $L=(1,4,7)$ in reverse gives $\Psi_{1,3}(\{1,5,6\})=(7,4,1)$.

Going backwards, insert $7$. With $r=4$ and $s=1$, the first candidate $r+3=7$ occurs. Divide $4+7$ into $5,6$, then insert $6,5,1$. The row count stays at three.
\end{example}

\Needspace{10\baselineskip}
\section{Recovering the unique predecessor}\label{sec:inverse}
In the forward direction, $X$ satisfies Definition~\ref{def:state} and $Y=(T\add r,W)$ denotes the proposed output, whose admissibility we must prove. In the backward direction, fix $Y\in\SSS(n)\mm\Start$ and take $T,r$ as in the backward rule. In both directions put $s=\toprow T$ and $\delta=r-s$.

\lead{Row counts.}
When we take a row, (ii) gives $r\ge s$. In a separation, stability of $T\add u$ implies $u-s\ge b$, so \eqref{eq:cut} gives $d\le u-s$ and again $r\ge s$. Thus $r=0$ forces $s=0$ and $T=\el$. Taking a row removes one entry on the right and separation adds one. The opposite change occurs on the left, with an extra row lost when $r=0$. Hence
\begin{equation}\label{eq:drop}
       M(X)-M(Y)=\ind{r=0}=\ind{T\add r=\el}.
\end{equation}
In particular, no forward move reaches an initial state. Conversely, at a noninitial $Y=(L,W)$ with $L$ nonempty, insertion moves one row from left to right and balancing increases the left count by one while decreasing the right count by one. For empty $L$, insertion adds one entry on the right, while balancing adds two rows on the left and removes one entry on the right. In this case $\#W<N$. Counting entries before checking their signs, we obtain in both branches
\[
       M(\inv Y)=M(Y)+\ind{L=\el}\le N .
\]

\lead{Offsets.}
Measure lengths from $r$ and put $\Delta(Y)=\{w-r:w\in W\}$, retaining multiplicities. By \eqref{eq:DI}, deleting one copy of $r+a$ sends each remaining offset $t$ to
\begin{equation}\label{eq:g}
             g_a(t)=t+5\cdot\ind{t\adj a}\qquad(t\in\ZZ).
\end{equation}
The bijection \eqref{eq:g} of $\ZZ$ adds five on the classes $a\pm2b$ and fixes the other three. In each class the elements of $S_b$ form an infinite progression of step five. Thus $g_a(S_b)$ omits from $S_b$ exactly the least member of each translated class. The allowed offsets below describe restrictions on individual entries. We check the weight and row count separately.

\Needspace{6\baselineskip}
\begin{lem}\label{lem:take}
Taking a row from an admissible state with stable left diagram and nonempty right diagram gives a state in $\SSS(n)\mm\Start$. A given $Y$ in this set arises by taking a row if and only if
\begin{equation}\label{eq:free}
  b\nmid\delta\quad\text{or}\quad
  \Delta(Y)\cap\{c_1,c_2\}=\el.
\end{equation}
Its predecessor is then uniquely determined as $(T,\ins_r W)$.
\end{lem}
\begin{proof}
Suppose we take $r$ from $(T,V)$. By (ii), $\delta=r-s\in S_b$. For each remaining $w\in V$ put $t=w-r$. Its new offset is $g_0(t)$.

If $b\mid\delta$, then $r$ starts its block. Rule~\eqref{eq:priority} selects it precisely when there is no smaller entry and no larger entry in its block. Thus the allowed offsets $t$ form $S_b$. The least members of the translated classes are $2,3$ for $b=1$ and $4,6$ for $b=2$. Hence
\[
             g_0(S_b)=S_b\mm\{c_1,c_2\}.
\]
If $b\nmid\delta$, then $b=2$ and $\delta$ is odd with $\delta\ge3$. The block is $\{r-1,r\}$. Since $r-1\ge s+2$, the remaining lengths may be any integers at least $r-1$. The extra offsets beyond $S_2$ are $-1,1$. They fill both vacancies, since $g_0(-1)=4$ and $g_0(1)=6$. Thus
\[
             g_0(S_2\cup\{-1,1\})=S_2.
\]
Both cases give (ii). Stability of $T$ and $\delta\in S_b$ give (i). For $b=1$ the missing offsets $2,3$ ensure (iii) if the new top rows are equal. Weight preservation and \eqref{eq:drop} now give an admissible noninitial state.

Conversely, fix $Y$ satisfying \eqref{eq:free}. By (i) and the empty diagram convention, $T$ is stable and $\delta\in S_b$. Apply $g_0^{-1}$ to each member of $\Delta(Y)$, add the origin $r$ back to each value and adjoin one copy of $r$. This gives $\ins_r W$. The two domains above ensure (ii) for the old state and give $r$ priority. The only possible negative offset is $-1$, in which case $r-1\ge s+2$. For $r=0$ the restored zero counts as a row on the right. The row count above and weight preservation ensure admissibility, and Lemma~\ref{lem:weight} gives uniqueness.
\end{proof}

\Needspace{5\baselineskip}
\begin{lem}\label{lem:cut}
Separating the top rows of an admissible state with unstable left diagram gives a state in $\SSS(n)\mm\Start$. A given $Y$ in this set arises by separation if and only if $b\mid\delta$ and $\Delta(Y)$ contains at least one of $c_1,c_2$. In that case take the first offset $a$ present in the order \eqref{eq:priority2} and set $x=r+a$. Then \eqref{eq:balance} gives the unique predecessor.
\end{lem}
\begin{proof}
Let the old state be $(T\add u\add v,V)$ and put $\varepsilon=v-u$. By (i) and instability, $\varepsilon$ is $0$ or $1$ for $b=1$ and is $0$ for $b=2$. By \eqref{eq:cut},
\[
 \delta=r-s=b\bigl(\fl{(u-s)/b}-1\bigr)\ge0,\qquad
 a=x-r=2d+\varepsilon .
\]
In particular $b\mid\delta$. If $s=0$ and $r>0$, then $r\ge b$. If $s>0$ and $b=1$, then $u-s\ge2$ and hence $r>s$. Thus $T\add r$ satisfies (i) and does not trigger (iii).

Let $\Omega_a$ be the set of allowed offsets $w-r$ for entries $w\in V$ before separation. Since $v-r=d+\varepsilon$, condition (ii) gives $d+\varepsilon+S_b$. Only for $b=1,\varepsilon=0$ must we also remove $3,4$ by (iii). Inserting $r+a$ applies $g_a^{-1}$ to the old offsets and adds one copy of $a$. Table~\ref{tab:offsets} concerns only the old entries.

\begin{table}[H]
\centering\small
\caption{Offsets of the old entries before and after separation, measured from the new top $r$.}
\label{tab:offsets}
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}ccccc@{}}
\toprule
$b$ & $a$ & $S_b\mm\Omega_a$ & $g_a^{-1}(\Omega_a)$ & Backward test if $b\mid\delta$\\
\midrule
$1$ & $3$ & $\{0,1\}$   & $S_1$ & Test $3$ first\\
$1$ & $2$ & $\{0,3,4\}$ & $S_1\mm\{3\}$ & Test $2$ if $3$ is absent\\
\addlinespace[2pt]
$2$ & $4$ & $\{0,3\}$   & $S_2$ & Test $4$ first\\
$2$ & $6$ & $\{0,2,4\}$ & $S_2\mm\{4\}$ & Test $6$ if $4$ is absent\\
\bottomrule
\end{tabular}
\end{table}

To check the table, note that $b\le d<2b$, so $a=2d+\varepsilon$ gives exactly the four pairs $(b,a)$ listed. Since $a\bmod5\in B_b$, the two classes translated by $g_a$ are $0$ and $2a$. Let $j$ be the least nonnegative residue of $2a$ modulo five. In table order $j$ takes the values $1,4,3,2$, each in the corresponding $S_b$. Hence
\[
                         g_a(S_b)=S_b\mm\{0,j\}.
\]
For $a=c_1$ the right side is $\Omega_a$. For $a=c_2$ we must also remove $c_1$ to obtain $\Omega_a$. Since $|c_1-c_2|=b$, we have $g_{c_2}(c_1)=c_1$, giving the fourth column.
After adjoining $a$ all offsets lie in $S_b$, so insertion is legal and (ii) holds. Weight preservation and \eqref{eq:drop} put the result in $\SSS(n)\mm\Start$. If the returned row has residual length $r+c_2$, the fourth column excludes the offset $c_1$. Thus at a noninitial state with $b\mid\delta$, if both candidates occur, Lemma~\ref{lem:take} rules out a deletion and the only possible return is $r+c_1$.

Conversely, choose $a$ as in the lemma. After removing one copy of $a$ from $\Delta(Y)$, all remaining offsets belong to $S_b$. For $a=c_2$ we also know that $c_1$ is absent. By the fourth column, applying $g_a$ puts all these offsets in $\Omega_a$. Thus $\del_x W$ meets the requirements on the old right diagram. By \eqref{eq:balance},
\[
           u=r+d,\qquad v=u+\varepsilon,\qquad
           d=\fl{a/2},\quad \varepsilon=a-2d .
\]
If $s=0$, then $u\ge b$. If $s>0$, then $u-s=\delta+d\ge2$ except possibly when $b=1$ and $r=s>0$, in which case (iii) already excludes both candidates. Thus $T\add u$ is stable and appending $v$ forces a separation. We have checked the row bound. Finally $b\mid\delta$ and $b\le d<2b$ give $b+((u-s)\bmod b)=d$. Repeating the forward move gives $Y$. Removing any copy of the same residual length gives the same multiset, so the predecessor is unique.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
By Lemmas~\ref{lem:take} and~\ref{lem:cut}, each noninitial state has a unique predecessor. A predecessor by deletion has a nonempty right diagram, and a predecessor by separation has an unstable left diagram. Neither is final. In each case the prescribed forward move recovers the given state, so the maps are inverses.
\end{proof}

\Needspace{5\baselineskip}
\begin{example}\label{ex:order}
Take $b=1$. At $(\el,\{2,3\})$ we stop if $N=2$. Now fix $N=3$. The same state is noninitial, $\delta=0$ and both candidates occur. Taking $3$ first gives $((1,2),\{2\})$. Taking $2$ first would give $((1,1),\{3\})$, where $3=1+2$ violates (iii).
For $b=2$ we again have $\delta=0$ and take $4$ first from $(\el,\{4,6\})$, obtaining $((2,2),\{6\})$. Taking $6$ first would give $((3,3),\{4\})$, violating (ii) since $4-3=1\notin S_2$.

Now take $b=2$ and $n=19$. Deleting $3$ from $(\el,\{2,3,4\})$ adds five to both $2$ and $4$, giving $((3),\{7,9\})$. Both $7=3+4$ and $9=3+6$ occur, but $\delta=3$ is odd, so we insert $3$ directly. Taking $7$ would give the admissible state $((5,5),\{9\})$, whose forward separation leads to $((2),\{4,8\})$.
\end{example}

\Needspace{9\baselineskip}
\section{One backward path for all partial sums}\label{sec:loss}
For each $X\in\SSS(n)\mm\End$ draw a directed edge from $X$ to $\F(X)$.

\begin{lem}\label{lem:finite}
The graph is a disjoint union of finite paths from $\Start$ to $\End$. On a path ending with $k$ rows on the left, for each $k\le j\le N$ exactly one state has $L=\el$ and $\#W=j$.
\end{lem}
\begin{proof}
The state space is finite since there are at most $N$ rows and every residual length or left row length is at most $n$. For $L=(a_1,\ldots,a_k)$ use lexicographic order on the sequences
\[
             \rho(L,W)=\bigl(M(L,W),a_1,\ldots,a_k,n+1\bigr).
\]
By \eqref{eq:drop}, $M$ never increases. When $M$ stays fixed, taking a row replaces the entry at the position of the final $n+1$ by a smaller positive integer $r$, while separation lowers the first changed entry from $u$ to $u-d>0$. Thus $\rho$ strictly decreases and there are no directed cycles. By Theorem~\ref{thm:local}, each noninitial vertex has a unique predecessor and each nonfinal vertex a unique successor. In both directions we reach an endpoint in finitely many steps.

Along the path $M$ goes from $N$ to $k$. Each decrease is by one and, by \eqref{eq:drop}, occurs exactly when the move ends with an empty left diagram. Counting also the initial state proves the second assertion.
\end{proof}
For $n=N=0$ the empty state forms a path of length zero. For $n=0<N$ the only path deletes zero exactly $N$ times. There are no states for $N=0,n>0$ or for $b=2,n=1$.

\lead{Relation to the involution principle.}
In the unsigned formulation of Ekhad and Zeilberger~\cite[p.~2]{EZ}, let $X,Y$ be finite sets with $A\subseteq X$ and $B\subseteq Y$. Given bijections $\varphi:X\to Y$ and $\psi:X\mm A\to Y\mm B$, send $a\in A$ to the first term $(\varphi\circ\psi^{-1})^j\varphi(a)$ in $B$, starting at $j=0$. Take
\[
 X=Y=\SSS(n),\qquad A=\Start,\quad B=\End,\qquad
 \varphi=\mathrm{id},\quad\psi=\inv .
\]
By Theorem~\ref{thm:local}, $\psi^{-1}=\F$, so the rule takes $a$ to the first state in $\End$ reached by iterating $\F$. The construction uses no signed cancellation. The strict decrease proved above also rules out cycles disjoint from the endpoints.

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Follow the path from $(\el,W)$ to $(L,\el)$ and read $L$ backwards to obtain $\PS(W)$. Conversely, write $\alpha\in\GN(n)$ in reverse order on the left, leave the right diagram empty and apply $\inv$ until the left diagram is empty and the right one has $N$ entries. Lemma~\ref{lem:finite} makes the two algorithms inverse.

Raise the bound to $N+1$. From the old initial state $(\el,W)$ take at least one backward step and stop the next time the left diagram is empty. The first step raises $M$ from $N$ to $N+1$ and it stays there until we stop. Denote the resulting right multiset by $\iota_{b,N}(W)$. Going forward to the first return to an empty left diagram recovers $(\el,W)$. This inverts $\iota_{b,N}$ on its image, proving injectivity. All subsequent forward steps are unchanged, so the diagram commutes.

Along this backward path only the stopping condition depends on the bound. Starting at a difference partition $\alpha$ of length $k$, successive visits to an empty left diagram give
\[
         W_j=\Psi_{b,j}^{-1}(\alpha),\qquad j=k,k+1,\ldots .
\]
For $\alpha=\el$ we include the initial $W_0=\el$.
\end{proof}

\Needspace{7\baselineskip}
\begin{example}\label{ex:zero}
Return to $(7)$ in the introduction with $b=1$. Inserting $7$ gives $W_1=\{7\}$. Inserting zero reduces $7$ to $2$, giving $W_2=\{0,2\}$. Simply adjoining zero now would raise the weight from $7$ to $12$. The backward rule retrieves $2$ and divides $0+2$ into two ones. Deleting $2$ turns the zero on the right into a five, so
\[
 (\el,\{0,2\})\xrightarrow{\inv}((1,1),\{5\})
 \xrightarrow{\inv}((1),\{1,5\})
 \xrightarrow{\inv}(\el,\{1,1,5\}).
\]
All residues of $W_3=\{1,1,5\}$ lie in $A_1$. Each subsequent step adjoins a single zero.
\end{example}
In general, if all residues of $W_j$ lie in $A_b$, neither candidate occurs and no entry satisfies $w\adj0$. If any residue lies in $B_b$, adjoining zero would increase the weight. Thus
\begin{equation}\label{eq:pad}
          W_{j+1}=W_j\mul\{0\}
          \quad\Longleftrightarrow\quad \{w\bmod5:w\in W_j\}\subseteq A_b .
\end{equation}

Detecting the onset of zero padding also requires knowing whether any residue lies in $B_b$. For $b=1$, going backwards from $(7,1)$ and $(5,3)$ to the first empty left diagram gives $\{1,7\}$ and $\{4,4\}$, respectively. Both have weight $8$ and two entries, and neither contains $3$ or $2$. Inserting zero in the first gives $\{0,1,2\}$, while the second already allows simple padding. In the latter case the classical inverse in Section~\ref{sec:merge} stops moving cells between diagrams and proceeds to split rows.

\Needspace{10\baselineskip}
\section{From partial sums to the classical identities}\label{sec:merge}
For $b=1$, Stanton~\cite[proof of Proposition 5.1]{Partial} observed that at fixed weight $n$ the groups of residues $2,3$ disappear once $N>n$.
We first give a bound for both values of $b$, then find the point of stabilization for each pair of partitions.
Let $\UU(n)$ consist of the finite multisets $U$ of weight $\omega(U)=n$ whose entries are positive and have residues in $A_b$. In particular, $\UU(0)=\{\el\}$.

\begin{lem}\label{lem:stable}
For $N\ge\fl{n/b}$, padding $U\in\UU(n)$ with $N-\#U$ zeros gives a bijection from $\UU(n)$ to $\WW(n)$.
On the backward path from $\alpha\in\GG(n)$, the first record $W_j$ with all residues in $A_b$ contains no zeros.
\end{lem}
\begin{proof}
Every entry of $U$ is at least $b$, and padding preserves weight. Conversely, suppose $W\in\WW(n)$ has an entry of residue in $B_b$. This entry is at least $2b$.
In particular, the least representatives of $B_2$ in $S_2$ are $4,6$. Each other positive entry is at least $b$, and each zero contributes five cells in its pair with the chosen entry.
With $z$ zeros we obtain
\[
           n\ge 2b+b(N-z-1)+5z\ge b(N+1)>n .
\]
Thus deleting all zeros inverts padding.

This also guarantees that the stated first record exists. Put $k=\ell(\alpha)$. If the record contains a zero, the forward move \eqref{eq:priority} simply deletes one zero and leaves the other entries unchanged.
For $j>k$ this gives an earlier $W_{j-1}$ already supported on $A_b$. For $j=k$ it reduces the total row count to $k-1$, making a terminal state with $k$ rows impossible. The first record for the empty partition is $W_0=\el$.
\end{proof}

\lead{Merging.}
We now match the partitions with parts of residues $b,-b$ to the elements of $\UU(n)$. For $\beta\in\RR(n)$, list the parts in two groups
\[
  5d_i+b\quad(0\le d_1\le\cdots\le d_p),\qquad
  5e_j-b\quad(1\le e_1\le\cdots\le e_m).
\]
Either group may be empty. With $m'$ rows currently in the second group, each row of residue $b$ must reserve $5m'$ cells.
If the least remaining parameter $d$ in the first group satisfies $d<m'$, its row is too short. Merge it with the row of rank $d+1$ in the current second group and set aside the resulting multiple of five. Repeat until the first group is empty or $d\ge m'$.

Before merger $i$ we have $m'=m-i+1$, so the condition is $d_i+i\le m$.
Since $d_i+i$ increases strictly, there are $k=h_b(\beta)$ mergers, leaving $s=m-k$ rows in the second group.
The ranks selected in the current second group are nondecreasing, so the original indices of the selected rows increase strictly. All $i-1$ earlier deletions precede the row selected at merger $i$. Thus its original index and the merged length are
\[
          j_i=d_i+i,\qquad 5t_i=5(d_i+e_{j_i})\qquad(1\le i\le k).
\]
We can therefore use the original lists throughout. Write $f_1,\ldots,f_s$ for the unselected parameters of the second group in order. Define
\[
 H_b(\beta)=
 \{5(d_i-s)+b:k<i\le p\}
 \mul\{5f_j-b:1\le j\le s\}
 \mul\{5t_i:1\le i\le k\}.
\]
The remaining rows of the first group have had their reserves deducted. We obtain $\#H_b(\beta)=p+m-k=\tau_b(\beta)$.

\lead{Connection with Algorithm Z.}
Stanton~\cite[Proposition 5.2]{Partial} used a Durfee rectangle for these classes when $b=1$.
Here, retain the zeros in $(d_p,\ldots,d_1)$. The first $p-k$ rows have length at least $s$ and the last $k$ rows have length at most $s$.
Removing a $(p-k)\times s$ rectangle leaves the parameters $d_i-s$ for $i>k$ on its right. Pairing the parameters below the rectangle with the second group is precisely Zeilberger's Algorithm Z
\cite[Proposition 3.1, (3.5)--(3.8)]{BZgeneral}. See also the earlier work of Andrews and Bressoud~\cite{AB84}, \cite[Section 3]{GuoZeng} and \cite[Lemma 1]{Fu}.
In the notation of \cite{BZgeneral}, put
\[
 A=s,\quad B=k,\quad \lambda(a)=d_{k+1-a},\quad
 \mu(l)=e_{m+1-l}-1 .
\]
For $a=k+1-i$ we have
\[
 A-\lambda(a)+a=m+1-j_i,\qquad
 \rho(a)=\lambda(a)+\mu(A-\lambda(a)+a)=t_i-1 .
\]
The unselected entries of $\mu$ are the remaining $f_j-1$. The rectangle may have height or width zero, and there are no pairs for $k=0$.
This identifies the index rule used in merging. We give a direct proof of the inverse formula in our setting.

\lead{Splitting.}
Given $U\in\UU(n)$, write its entries of residue $-b$ in nondecreasing order as $5f_j-b$ for $1\le j\le s$. List its multiples of five in nondecreasing order as $5t_1,\ldots,5t_k$.
First add $5s$ to each entry of residue $b$. For a positive integer $t$ define
\begin{equation}\label{eq:split}
 d(t)=\#\{j:1\le j\le s,\ f_j+j\le t\},\qquad
 e(t)=t-d(t).
\end{equation}
Split $5t_i$ into $5d(t_i)+b$ and $5e(t_i)-b$, retaining all the original $5f_j-b$. Sorting the parts in nonincreasing order gives $K_b(U)$. The table of values $f_j+j$ stays fixed throughout (Example~\ref{ex:merge}).

\begin{prop}\label{prop:outer}
The maps $H_b:\RR(n)\to\UU(n)$ and $K_b$ are inverses. If $\nu(U)$ counts the positive multiples of five in $U$, then
\[
             \ell(K_b(U))=\#U+\nu(U).
\]
\end{prop}
\begin{proof}
Merging preserves area. Since $d_i\ge s$ for $i>k$, each entry stays positive after deduction of the reserves.
Within $A_b$ only the residues $b$ and $-b$ are related by $\adj$, so \eqref{eq:weight} restores exactly the $5s(p-k)$ cells deducted.

Precisely $j_i-i=d_i$ unselected entries precede the original entry of rank $j_i$ in the second group.
Hence $f_j\le e_{j_i}$ for $j\le d_i$ and $f_j\ge e_{j_i}$ for $j>d_i$.
Thus $f_j+j\le t_i$ for $j\le d_i$, whereas $f_j+j\ge t_i+1$ for $j>d_i$ even if $f_j=e_{j_i}$. Hence $d(t_i)=d_i$, and splitting recovers the original pair. The $t_i$ are nondecreasing, and ties preserve multiplicities.

Conversely, take any $U$. Since the values $f_j+j$ increase strictly and are at least $j+1$, we have $0\le d(t)\le\min(s,t-1)$ for $t\ge1$, and $0\le d(t+1)-d(t)\le1$.
Thus both $d(t)$ and $e(t)$ are nondecreasing, with $e(t)\ge1$. Set $f_0=0,\ f_{s+1}=+\infty$. By \eqref{eq:split},
\[
              f_{d(t)}\le e(t)\le f_{d(t)+1}.
\]
Place $e(t_i)$ between $f_{d(t_i)}$ and $f_{d(t_i)+1}$, using increasing order of $i$ within each gap. The second group is then sorted, and the inserted entry has index $d(t_i)+i$.
The restored original parameters of the first group are at least $s$, so we may put $d(t_1),\ldots,d(t_k)$ first. The order of equal parameters has no effect on the multiset.
The first $k$ parameters satisfy $d(t_i)+i\le s+k$. Any next parameter is at least $s$ and fails the merger test.
Thus merging undoes all the splits, and deduction of the reserves recovers $U$. Each split adds one row, proving the length formula.
\end{proof}

\begin{example}\label{ex:merge}
Take $b=1$ and $\beta=(14,11,9,6,4,4,1)$. The parameter lists are $(0,1,2)$ and $(1,1,2,3)$.
Choose the original positions $1,3$ in the second group to merge $1+4=5$ and $6+9=15$.
The rows $4,14$ remain, so the row of length $11$ reserves ten cells. Thus $H_1(\beta)=\{1,4,5,14,15\}$ has weight $39+10=49$.
To split, first restore the row of length $1$ to length $11$. The list $(f_1,f_2)=(1,3)$ gives the test values $(2,5)$.
Hence $d(1)=0$ and $d(3)=1$, yielding the pairs $1,4$ and $6,9$ respectively.

All copies of a repeated multiple of five use the same test values. For instance, take $U=\{1,4,10,10\}$. The only test value is $f_1+1=2$. Both tens give $d(2)=1$ and split into $6,4$. Restoring the residual length $1$ to $6$ gives $K_1(U)=(6,6,6,4,4,4)$. Merging uses the original positions $2,3$ in the second group and recovers $U$.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $N\ge\fl{n/b}$. Then $\GN(n)=\GG(n)$. By Proposition~\ref{prop:outer}, Lemma~\ref{lem:stable} and Theorem~\ref{thm:finite}, the following composition is a bijection
\[
   \RR(n)\xrightarrow{H_b}\UU(n)
   \xrightarrow{\ \mathrm{pad}\ }\WW(n)
   \xrightarrow{\PS}\GG(n).
\]
The first moves delete the padding zeros one at a time, leaving all other entries unchanged. The composition is independent of $N$ and defines $\Phi_b$. In practice we can start at $(\el,H_b(\beta))$ and go forward to the end.

Put $\alpha=\Phi_b(\beta)$ and go backwards from $\alpha$. Stop the first time the left diagram is empty and all residues on the right lie in $A_b$. Call this record $W_j$.
By Lemma~\ref{lem:stable}, $j\le N$ and $W_j$ has no zeros. By \eqref{eq:pad} only zeros are added between $W_j$ and $W_N$.
Deleting all zeros from $W_N$ gives $H_b(\beta)$ uniquely. Hence $W_j=H_b(\beta)$, and applying $K_b$ recovers $\beta$.
Consequently $j=\tau_b(\beta)$ and
\[
 W_i=H_b(\beta)\mul\{0^{\,i-\tau_b(\beta)}\}\qquad(i\ge\tau_b(\beta)),
\]
where the exponent denotes multiplicity. Every earlier record contains an entry of residue in $B_b$, so \eqref{eq:pad} rules out simple padding. This proves \eqref{eq:exact}.
The records begin at $\ell(\alpha)$, giving $\ell(\alpha)\le\tau_b(\beta)\le\ell(\beta)$.
On the unpadded forward path, let $z_{\mathrm{take}}$ count deletions of zero and $z_{\mathrm{sep}}$ count separations leaving $r=0$. By \eqref{eq:drop},
\begin{equation}\label{eq:rows}
 \ell(\beta)-\ell(\Phi_b(\beta))=h_b(\beta)+z_{\mathrm{take}}+z_{\mathrm{sep}}.\qedhere
\end{equation}
\end{proof}
The staircase decomposition in the introduction and the independent part multiplicities on the residue side now give \eqref{intro:rrone} and \eqref{intro:rrtwo} in $\ZZ[[q]]$ by Theorem~\ref{thm:main}.

To decide when to split in the classical inverse, keep a count of the entries on the right with residues in $B_b$. The shifts by five in \eqref{eq:DI} preserve residues, so only the inserted or deleted entry can change the count. Apply $K_b$ when the left diagram is empty and the count is zero. Otherwise take a backward step as in Section~\ref{sec:moves}.

At weight $5$, $H_1(4,1)=\{5\}$, so $\Phi_1(4,1)=(5)$.
Bressoud and Zeilberger~\cite[p.~315, Example 3]{BZ} send $(4,1)$ to $(3,2)$ in the auxiliary set $B(5)$. Undoing their staircase change on p.~313 gives $(4,1)$. This distinguishes the two specific matchings.

\lead{Two paths of weight twelve.}
The starting point in Example~\ref{ex:first} comes from $\beta=(6,4,1,1)$. Merging $1+4=5$ gives $H_1(\beta)=\{1,5,6\}$.
That example gives $\Phi_1(\beta)=(7,4,1)$. The merger accounts for the entire drop in length.

\Needspace{16\baselineskip}
\begin{example}\label{ex:second}
Take $b=2$ and $\beta=(3,3,2,2,2)$. Merging $2+3=5$ twice gives $H_2(\beta)=\{2,5,5\}$. Deleting $2,5,5$ in order brings us to step $3$ of the table.
Each move produces the state shown on its line. The dashed boxes track the same strip of five cells.
\begin{center}
\small
\def\cellunit{2.75mm}
\setlength{\tabcolsep}{2pt}
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}cccccc@{}}
\toprule
 $i$ & $\F\downarrow$ & $L$ & Left\hspace{18mm}Right & $W$ & $M$ \\
\midrule
 $3$ & $\del_5$ & $(2,5,5)$ &
 \diagramstate{\cells{-10}{-1.5}{2}{moved}\cells{-10}{-.5}{5}{moved}\cells{-10}{.5}{5}{moved}}%
              {\node[slate] at (5.5,0) {$\el$};} & $\el$ & $3$\\
 $4$ & $\cut_{5,5}$ & $(2,2)$ &
 \diagramstate{\cells{-10}{-1}{2}{moved}\cells{-10}{0}{2}{moved}}%
              {\cells{1}{-.5}{8}{link}} & $\{8\}$ & $3$\\
 $5$ & $\cut_{2,2}$ & $\el$ &
 \diagramstate{\node[slate] at (-5.5,0) {$\el$};}%
              {\cells{1}{-1}{4}{link}\cells{1}{0}{3}{link}\cells{4}{0}{5}{reserve}\markcells{4}{0}{5}} & $\{3,4\}$ & $2$\\
 $6$ & $\del_3$ & $(3)$ &
 \diagramstate{\cells{-10}{-.5}{3}{moved}}%
              {\cells{1}{-.5}{9}{link}\markcells{5}{-.5}{5}} & $\{9\}$ & $2$\\
\bottomrule
\end{tabular*}
\end{center}
At step $3$ the right diagram is empty, yet the left still requires two separations. First $d=3$ leaves a row of length $2$ on the left and returns a row of length $8$ to the right. Next $d=2$ leaves a zero row that we omit. Returning $4$ reduces the residual length $8$ to $3$.
Since $3$ belongs to the block $\{2,3\}$, we take it before $4$. The reserved strip moves to the row of length $4$ as in Figure~\ref{fig:strip}.
Finally we take $9$, and $L=(3,9)$ gives $\Phi_2(\beta)=(9,3)$. Here \eqref{eq:rows} reads $5-2=2+0+1$.

In reverse, first insert $9$. At step $6$ we have $9=3+6$, but $\delta=3$ is odd, so we insert $3$.
At step $5$ the left is empty. Since $W_2=\{3,4\}$ still contains $4$ of residue in $B_2$, we must retrieve $4$ and divide $0+4$ into $2,2$.
At step $4$ divide $2+8$ into $5,5$. Inserting $5,5,2$ gives $W_3=\{2,5,5\}$, where splitting can begin. The table of test values is empty, so both copies of $5$ split into $2,3$. The remaining part $2$ completes $\beta$.
\end{example}

\lead{Three thresholds.}
The count $\#\GN(n)$ stabilizes at $N=k_b^{\max}(n)$, where
\[
 k_b^{\max}(n)=\max_{\alpha\in\GG(n)}\ell(\alpha)
             =\max\{k\in\ZZ_{\ge0}:k(k+b-1)\le n\}.
\]
Here and below the maximum of the empty set is zero. The equality follows from the staircase decomposition, since for $k>0$ we can add all remaining weight to the top row of the staircase.
For a fixed pair the records grow only by padding from $\tau_b(\beta)$ onwards. The least bound for which this holds for all pairs is
\[
 T_b(n)=\max_{\beta\in\RR(n)}\tau_b(\beta)=\max_{U\in\UU(n)}\#U .
\]
For $b=1,n=7$ the count stabilizes at $2$, the pair containing $(4,1,1,1)$ at $3$, and the pair containing $(1^7)$ at $7$.
An individual pair can also stabilize earlier than the count, as for the single part $(6)$ with $\tau_1((6))=1<k_1^{\max}(6)=2$.

Explicitly,
\[
 T_1(n)=n,\qquad
 T_2(n)=\begin{cases}
   \fl{n/2}-1 & n\ge5,\ n\equiv1\pmod2,\\
   \fl{n/2} & n\equiv0\pmod2\orr n\in\{1,3\}.
 \end{cases}
\]
For $b=1$ take $n$ copies of $1$. For $b=2$ and even $n$ take $n/2$ copies of $2$. Also $T_2(1)=0,\ T_2(3)=1$.
For $b=2,n=2a+1$ with $a\ge2$, taking $a$ positive entries leaves just one cell to spare. The only possibility would be $a-1$ copies of $2$ and one $3$.
But $2\sim_2 3$, so this would cost a further $5(a-1)$ cells. Taking $a-2$ copies of $2$ and one $5$ gives $a-1$ entries of weight $n$.

\Needspace{17\baselineskip}
\lead{Different records with the same outline.}
For any $m\ge0$, take $\beta=((5-b)^m,b^{m+2})$. After $m$ mergers we have $\{b,b,5^m\}$.
Delete the two copies of $b$ and separate them. Since $2b\adj5$, returning $2b$ reduces each $5$ to zero. Each subsequent deletion of zero adds five to the only positive residual length.
After $i$ such deletions the state is
\[
   (\el,\{0^{m-i},2b+5i\})\qquad(0\le i\le m).
\]
Its right component is $W_{m+1-i}$. The right diagram has just one visible row, of length $2b+5i+5(m-i)=5m+2b$ throughout. We can take the entire row only at $i=m$, so $\Phi_b(\beta)=(5m+2b)$. Here $\tau_b(\beta)=m+2$, $h_b(\beta)=z_{\mathrm{take}}=m$ and $z_{\mathrm{sep}}=1$.
For $b=m=1$ this is Example~\ref{ex:zero}. Figure~\ref{fig:zero} shows the last two steps. In reverse, for $i>0$ the entry $2b+5i$ has residue in $B_b$ but exceeds both candidates, so we must insert zero. At $i=0$ we retrieve $2b$ and divide it into $b,b$.
\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.385cm,y=.385cm,>=Stealth,font=\small]
 \cells{0}{0}{2}{link}\cells{2}{0}{5}{reserve}
 \node[below] at (3.5,-.2){$W=\{0,2\}$};
 \draw[->,thick,slate] (8.4,.5)--(12,.5) node[midway,above=2pt] {$\del_0$};
 \cells{13.4}{0}{7}{link}
 \node[below] at (16.9,-.2){$W=\{7\}$};
 \draw[->,thick,slate] (21.8,.5)--(25.4,.5) node[midway,above=2pt] {$\del_7$};
 \cells{26.8}{0}{7}{moved}
 \node[below] at (30.3,-.2){$L=(7)$};
\end{tikzpicture}
\caption{For $b=m=1$, the first deletion releases the strip of five. The second moves all seven cells to the left.}
\label{fig:zero}
\end{figure}

\lead{Residue partitions at a finite bound.}
Stanton~\cite[Section 3, Question 2]{Partial} asks for conditions at finite $N$ using only parts of residues $1,4$ for the first identity.
At the end of Section 8 he mentions Kadell's injection~\cite{Kadell} comparing two classes of residue partitions. Here we can characterize the middle class below directly by the parts. For fixed $n$, with $\beta\in\RR(n)$ throughout, we have
\[
 \{\ell(\beta)\le N\}\subseteq
 \{\tau_b(\beta)\le N\}\subseteq
 \{\ell(\Phi_b(\beta))\le N\}.
\]
Both inclusions can be strict. For $b=1$, take $N=1,\ \beta=(4,1)$ for the first and $N=2,\ \beta=(4,1,1,1)$ for the second.
With the notation of \eqref{eq:tau}, we have
\[
 \tau_b(\beta)\le N\quad\Longleftrightarrow\quad
 p\le N\quad\andd\quad m+\#\{i:d_i>N-p\}\le N .
\]
If $p+m\le N$, both sides hold. Otherwise put $a=p+m-N>0$. The left side requires $h_b(\beta)\ge a$, equivalently $a\le p$ and $d_a\le m-a=N-p$. This says that $p\le N$ and at least $a$ of the $d_i$ are at most $N-p$, precisely the condition on the right.
For $\ell(\Phi_b(\beta))\le N$, equations \eqref{eq:exact} and \eqref{eq:pad} show that this test covers exactly the case in which all residues of $W_N$ lie in $A_b$.
Records with a residue in $B_b$, such as $\{0,2\}$ for $b=1,N=2$, must still be counted separately. This gives a partial answer to Question 2.

\clearpage
\section{Comparing length distributions}\label{sec:poly}
Fix $b,n$. Write
\[
 R_{b,n}(z)=\sum_{\beta\in\RR(n)}z^{\ell(\beta)},\qquad
 G_{b,n}(z)=\sum_{\alpha\in\GG(n)}z^{\ell(\alpha)} .
\]
Let $\VV(n)$ consist of finite multisets $V$ of weight $\omega(V)=n$ with entries in $S_b$ and at least one entry of residue in $B_b$.
The estimate in Lemma~\ref{lem:stable} shows that each $V\in\VV(n)$ has fewer than $\fl{n/b}$ entries.
Write $[m]_z=\sum_{i=0}^{m-1}z^i$, in particular $[0]_z=0$.

\begin{prop}\label{prop:length}
For $b=1,2$ and $n\ge0$, we have the polynomial identity
\begin{equation}\label{eq:length}
 \frac{R_{b,n}(z)-G_{b,n}(z)}{z-1}
 =\sum_{U\in\UU(n)}z^{\#U}[\nu(U)]_z+\sum_{V\in\VV(n)}z^{\#V}.
\end{equation}
The coefficient of $z^j$ on the right is the number of residue partitions with more than $j$ parts minus the number of difference partitions with more than $j$ parts.
\end{prop}
\begin{proof}
Let $G_{\le j},R_{\le j}$ count the partitions in the two classes with at most $j$ parts.
By Theorem~\ref{thm:finite}, $G_{\le j}$ counts multisets of size $j$ on the right. When all residues lie in $A_b$, deleting zeros gives a unique $U\in\UU(n)$, and padding reverses the deletion.
Together with Proposition~\ref{prop:outer} this gives
\[
\begin{aligned}
 G_{\le j}&=\#\{U\in\UU(n):\#U\le j\}+\#\{V\in\VV(n):\#V=j\},\\
 R_{\le j}&=\#\{U\in\UU(n):\#U+\nu(U)\le j\}.
\end{aligned}
\]
Subtracting the two expressions leaves, in the first term, precisely the objects with $\#U\le j<\#U+\nu(U)$. Since the two classes have equal size, $G_{\le j}-R_{\le j}$ is also the stated difference of tail counts.
Multiplying by $z^j$ and summing over $j\ge0$ gives $(G_{b,n}(z)-R_{b,n}(z))/(1-z)$ on the left, proving \eqref{eq:length}.
\end{proof}

\lead{Contribution of a single pair.}
The proof of Proposition~\ref{prop:length} used only the finite counting identity and the length formula for splitting. The bijection also tells us where the row count first falls to $j$ for each pair.
Let $\alpha=\Phi_b(\beta)$. The pair contributes one to the excess when $\ell(\alpha)\le j<\ell(\beta)$.
\begin{enumerate}
\item If $\tau_b(\beta)\le j<\ell(\beta)$, the count first falls to $j$ during merging. Record $U=H_b(\beta)$ and $j-\#U\in\{0,\ldots,\nu(U)-1\}$. Recover $\beta$ as $K_b(U)$.
\item If $\ell(\alpha)\le j<\tau_b(\beta)$, the count first falls to $j$ during the moves between diagrams. By \eqref{eq:exact} and \eqref{eq:pad}, $W_j\in\VV(n)$. Conversely, for any $V\in\VV(n)$ of size $j$, set $\alpha=\Psi_{b,j}(V)$ and $\beta=\Phi_b^{-1}(\alpha)$. Then $W_j=V$, giving $\ell(\alpha)\le j<\tau_b(\beta)$.
\end{enumerate}

\Needspace{9\baselineskip}
\begin{cor}\label{cor:marks}
Let $C_{b,n}(z)$ denote the right side of \eqref{eq:length}. For $k\ge1$,
\[
 \sum_{\beta\in\RR(n)}\binom{\ell(\beta)}k-
 \sum_{\alpha\in\GG(n)}\binom{\ell(\alpha)}k
 =[t^{k-1}]C_{b,n}(1+t)\ge0 .
\]
\end{cor}
\begin{proof}
Set $z=1+t$ in \eqref{eq:length}, multiply by $t$ and take the coefficient of $t^k$. Each monomial $z^j$ on the right contributes $\binom{j}{k-1}$.
\end{proof}

\Needspace{15\baselineskip}
\lead{Marking positions.}
To interpret Corollary~\ref{cor:marks}, mark $k$ distinct rows of $\alpha$, numbering the rows from the top. Keep the same row numbers in $\Phi_b^{-1}(\alpha)$. Theorem~\ref{thm:main} makes this an injection.
Row indices distinguish parts of equal size. O'Hara and Stanton~\cite{OHara15,OHara19} studied refinements that assign weights or marks to specified part values.

The marked residue partitions $\beta$ omitted by this injection are exactly those whose largest marked row number $j+1$ exceeds $\ell(\Phi_b(\beta))$.
The other $k-1$ marks can occupy any of the first $j$ positions. In the two cases above record $U$ and $j-\#U$, or $V=W_j$, together with these $k-1$ positions.
To invert, recover $\beta$ and $j$, then restore the mark on row $j+1$. This pairs each omitted object with a choice counted by $[t^{k-1}]C_{b,n}(1+t)$.

The excess is zero for $k=0$. For $k=1$ it is $C_{b,n}(1)$, for which Ballantine and Folsom~\cite[Theorems 3.1 and 4.1]{BF} gave a combinatorial interpretation.
Folsom~\cite[Theorems 1.1 and 1.2, Problems 1 and 2]{Fo} proved the moment inequalities and observed that the proofs yield combinatorial interpretations.
Problem 1 asks for a simpler, manifestly positive description for the first identity when $k\ge2$. Problem 2 asks for such a description at every order for the second identity and for a simpler proof, in particular an injection simpler than the one at the end of Folsom's proof of her Theorem~1.2.
The two classes of objects above give a uniform nonnegative description for both values of $b$. The injection preserving marked positions uses $\Phi_b^{-1}$.

The comparison of tails is stronger in general. For instance, the two lists of lengths $(1,3)$ and $(2,2)$ have equal first moments, and the first has at least as large a binomial moment of every order. Yet it has only one length above $1$, whereas the second has two.

\Needspace{12\baselineskip}
\begin{example}
For $b=1,n=6$ and $k=2$, Folsom~\cite[p.~4 of the author's version]{Fo} obtains binomial moments $18$ and $2$. We decompose the excess by following the three pairs. The last two columns give their contributions to the two sums in \eqref{eq:length}.
\begin{center}
\small
\begin{tabular*}{.92\linewidth}{@{\extracolsep{\fill}}ccccc@{}}
\toprule
$\beta$ & $H_1(\beta)$ & $\Phi_1(\beta)$ & Merging & Moves between diagrams\\
\midrule
$(6)$     & $\{6\}$   & $(6)$   & $0$   & $0$\\
$(4,1,1)$ & $\{1,5\}$ & $(5,1)$ & $z^2$ & $0$\\
$(1^6)$   & $\{1^6\}$ & $(4,2)$ & $0$   & $z^2+z^3+z^4+z^5$\\
\bottomrule
\end{tabular*}
\end{center}
Starting from $(1^6)$ we read off
\[
 W_6=\{1^6\},\quad W_5=\{1^4,2\},\quad W_4=\{1^2,2^2\},\quad W_3=\{2^3\},\quad W_2=\{3,3\}.
\]
The last four records make up $\mathcal V_1(6)$. The two terms $z^2$ come from different pairs. The row count for $(4,1,1)$ drops to two during merging, while that for $(1^6)$ first reaches two at $W_2$. For $k=2$ these pairs contribute $2$ and $2+3+4+5=14$, respectively. Hence
\[
 C_{1,6}(z)=2z^2+z^3+z^4+z^5,\qquad C_{1,6}(1)=5,\qquad C'_{1,6}(1)=18-2=16 .
\]
\end{example}

\clearpage
\appendix
\section{Mean number of steps}\label{sec:steps}
The backward rule uses at most two membership tests to select a branch.
If each residue class on the right is stored with a common offset, a simultaneous shift in \eqref{eq:DI} changes just two offsets.
We count only the forward moves between diagrams or their inverses, excluding mergers, splits and the cost of implementing a move.

\begin{prop}\label{prop:mean}
Fix $n>0$ with $\GG(n)\ne\el$ and take $N=\fl{n/b}$.
Choose a pair of weight $n$ uniformly at random. If $D$ is the number of moves along its path at this bound, then
\[
 \mathbb E D\le N+4\sum_{v=1}^n\fl{\frac{n}{v}}\le N+4n(1+\log n).
\]
The same upper bound holds when padding is omitted.
\end{prop}
\begin{proof}
Let $C$ count separations on the forward path. Each separation increases $\#W$ by one and each deletion decreases it by one.
Since $\#W$ goes from $N$ to zero, $D=N+2C$. Omitting the padding gives $\tau_b(\beta)+2C$ moves.
By Lemma~\ref{lem:finite}, separations over all paths correspond bijectively to states with an unstable left diagram.

For such a state $(L,W)$ write $L=T\add u\add v$, where $u\le v$ and $T\add u$ is stable.
Let $t=\#W$. Subtracting $v$ from every entry of $W$ leaves all pairwise differences unchanged and gives entries in $S_b$ by (ii). Thus
\[
 V=\{w-v:w\in W\}\in\mathcal W_{b,t}(\omega(W)-tv),\qquad
 \gamma=\Psi_{b,t}(V).
\]
Put $a=t-\ell(\gamma)+1\ge1$ and $\chi=\ind{1\in\gamma}$.
Form $\eta$ by combining the rows of $T\add u$ with the parts $v+g$ for all parts $g\ge2$ of $\gamma$, in decreasing order.
The first group is nonempty and has largest part $u\le v$. Every part in the second group is at least $v+2$. Hence $\eta$ is a difference partition.
Since $\gamma$ has at most one part equal to one,
\[
 |\eta|=|L|-v+|\gamma|-\chi+v(\ell(\gamma)-\chi)=n-av-\chi(v+1).
\]
Fix $(v,a,\chi)$. Adding the missing weight $av+\chi(v+1)$ to the largest part of $\eta$ gives a member of $\GG(n)$.
To invert, first subtract this weight from the largest part.
Separate the parts of $\eta$ at most $v$ from those greater than $v$.
The former recover $T,u$. Subtract $v$ from each of the latter and restore a part $1$ according to $\chi$ to obtain $\gamma$.
Now $t=a+\ell(\gamma)-1$. Applying $\Psi_{b,t}^{-1}$ and adding $v$ to each entry recovers $W$.
Thus each triple accounts for at most $\#\GG(n)$ states.

There are at most $2\sum_{v=1}^n\fl{n/v}$ triples since $av\le n$. Thus the sum of $C$ over all paths is at most $2\#\GG(n)\sum_{v=1}^n\fl{n/v}$.
Divide by the number $\#\GG(n)$ of paths to bound $\mathbb E C$.
Substitution and $\sum_{v=1}^n1/v\le1+\log n$ prove the result.
\end{proof}
Proposition~\ref{prop:mean} bounds the mean number of moves under uniform sampling. It gives no worst-case running time bound.

\clearpage
\begingroup
\small
\pdfbookmark[1]{\refname}{bibliography}

\endgroup
\end{document}